\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventy-first paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\mylink}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\F}{\mathbb F}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\Kcal}{\mathcal K}
\newcommand{\Fcal}{\mathcal F}

\newcommand{\Ucal}{\mathcal U}

\newcommand{\smin}{s_{\min}}
\newcommand{\lmin}{\lambda_{\min}}

\hypersetup{pdftitle={CGI 71 — Optimal Actuator Design at Every Rank: A Short-Time Limit and the Failure of Attainment}}
\title[CGI 71 --- Optimal actuator design at every rank]{CGI 71 --- Optimal Actuator Design at Every Rank:\\ A Short-Time Limit and the Failure of Attainment}
\begin{document}
\begin{abstract}
For a linear system with a fixed total actuator gain, we prove that
maximizing a Gramian eigenvalue over rank-constrained inputs and taking
its leading small-time coefficient commute. In particular this settles
the intermediate-rank question of Tr\'elat and Zuazua for the smallest
eigenvalue. The supremum of the fixed-input coefficients can fail
to be attained. We characterize attainment and express the coefficient
as an optimization over input subspaces. A polynomial change of test
vector gives a uniform upper bound even along degenerating Kalman
filtrations. For a fixed multi-input pair the same polynomials give
two-term expansions for the spectral blocks and first-order expansions
of their projections. When two Kalman steps suffice we also obtain a
two-term design formula, explicit for Hermitian dynamics. For two three-mode heat systems
we compute the optimal energy at every horizon and show that their
optimized smallest eigenvalues first differ at order six.
\end{abstract}
\maketitle

\subsection*{An input that cannot be switched off}
Take three states with dynamics \(A=\diag(-1,0,1)\).
With a unit budget for two inputs, put a fraction \(1-\delta\)
in the direction \((-1,0,1)^*/\sqrt2\) and the remaining
fraction \(\delta\) in the middle coordinate. The cost of reaching
the hardest unit target from zero is the reciprocal of the smallest
eigenvalue of the controllability Gramian \(G_T\).
For each fixed split we obtain the following short-time coefficients.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Second input share \(\delta\)&\(10\%\)&\(1\%\)&\(0.1\%\)&\(0\)\\
\midrule
\(\displaystyle\lim_{T\downarrow0}T^{-3}\lambda_{\min}(G_T)\)
&\(0.075\)&\(0.0825\)&\(0.08325\)&\(0\)\\
\bottomrule
\end{tabular}
\end{center}
The coefficient approaches \(1/12\) as the share decreases to zero
through positive values. At zero the middle coordinate becomes
unreachable. No fixed pair of inputs attains \(1/12\)
(Example~\ref{ex:three}).

Tr\'elat and Zuazua \cite[pp.~10--11]{TZrank} asked whether
horizon-dependent designs at intermediate ranks could exceed the
supremum of the fixed-input coefficients. Theorem~\ref{thm:lead}
proves equality and characterizes attainment. Section~\ref{sec:heat}
gives a second example on a square torus. Two triples of Fourier modes
have the same optimized coefficients through order five. Their first
difference occurs at order six.

\section{The leading coefficient under a rank constraint}\label{sec:main}

Consider \(\dot x=Ax+Bu\) in \(\F^n\), with \(\F=\R\) or \(\C\).
We fix \(A\) and allow \(B\) to depend on the horizon \(T>0\).
Under a unit gain budget, define
\begin{equation}\label{eq:gram}
 \begin{aligned}
 G_T(B)&=\int_0^T\ee^{tA}BB^*\ee^{tA^*}\dd t,\\
 \gamma_{k,q}(A,T)&=\max_{B\in\F^{n\times k},\ \norm B_{\rm F}=1}
                      \lambda_q(G_T(B)),\qquad 1\le k,q\le n .
 \end{aligned}
\end{equation}
We list eigenvalues in decreasing order with multiplicity. An input
matrix may have zero columns. Equivalently its covariance \(X=BB^*\)
ranges over positive semidefinite matrices of trace one and rank at
most \(k\). At \(q=n\), maximizing the smallest eigenvalue minimizes
the worst energy required to reach a unit target from zero, whenever
controllability is possible.

Let
\[
 \Kcal_j(B)=\sum_{a=0}^{j-1} A^a\ran B,\qquad
 r_j(B)=\dim\Kcal_j(B),\qquad \Kcal_0(B)=\{0\}.
\]
Write \(s\) for the least \(j\ge1\) for which some admissible \(B\)
satisfies \(r_j(B)\ge q\). If no such \(j\) exists,
\(\gamma_{k,q}(A,T)=0\) at every \(T\), by analyticity of the
exponential and the Gramian quadratic form. Assume henceforth
that \(s\) is finite. Put
\begin{equation}\label{eq:defs}
 \begin{aligned}
 d&=s-1,& m(B)&=q-r_d(B)>0,& E(B)&=\Kcal_d(B)^\perp,\\
 R(B)&=P_{E(B)}A^d B,&
 a(B)&=s_{m(B)}(R(B))^2,&
 \kappa_j&=\frac{(j!)^2}{(2j+1)((2j)!)^2}.
 \end{aligned}
\end{equation}
Here \(P_E\) is orthogonal projection and \(s_i\) a singular value, padded by zeros.

\begin{thm}[Optimization and the small-time limit]\label{thm:lead}
For every \(k,q\) as above,
\begin{equation}\label{eq:limit}
 \lim_{T\downarrow0}\frac{\gamma_{k,q}(A,T)}{T^{2d+1}}
 =\sup_{\norm B_{\rm F}=1}
    \lim_{T\downarrow0}\frac{\lambda_q(G_T(B))}{T^{2d+1}}
 =\kappa_d\sup_{\norm B_{\rm F}=1} a(B)>0 .
\end{equation}
The suprema are over \(n\times k\) inputs. Each fixed-input limit
equals \(\kappa_d a(B)\). There is a constant \(C\) independent of
\(B\) such that for all sufficiently small \(T>0\),
\begin{equation}\label{eq:unif}
 T^{-2d-1}\lambda_q(G_T(B))\le\kappa_d a(B)+CT .
\end{equation}
A single fixed input attains the supremum of the coefficients
if and only if \(s=1\) or \(q=ks\).
\end{thm}

At \(q=n\), Tr\'elat and Zuazua \cite[Proposition~2.8]{TZrank}
proved the power law, existence of the optimal leading coefficient,
and the lower bound by the supremum of the fixed-input coefficients.
They asked if equality persists at intermediate ranks
\cite[pp.~10--11]{TZrank}. Formula \eqref{eq:limit} answers this
question affirmatively. The uniform upper estimate
\eqref{eq:unif} applies even along sequences on which the ranks of
the Kalman matrices drop in the limit.

\begin{ex}[An unattained coefficient]\label{ex:three}
Let \(A=\diag(-1,0,1)\), \(n=q=3\) and \(k=2\). Then \(d=1\).
For a rank-two covariance \(X\) and unit \(v\in\ker X\) the
coefficient divided by \(\kappa_1=1/12\) is
\(v^*AXAv\le\norm X<1\). A rank-one covariance gives zero.
For \(u=(-1,0,1)^*/\sqrt2\), set
\[
 X_\delta=(1-\delta)uu^*+\delta e_2e_2^*,\qquad 0<\delta<1 .
\]
With \(v=(1,0,1)^*/\sqrt2\) one has \(Av=u\), so the coefficient
is \((1-\delta)/12\). The optimal leading coefficient is \(1/12\).
At the limiting covariance \(uu^*\) the middle coordinate is
unreachable. Thus the equality of the two optimizations in
\eqref{eq:limit} genuinely requires a supremum on the fixed-input
side.
\end{ex}

\subsection*{Further results and context}
Section~\ref{sec:space} eliminates the covariance weights and proves
the attainment criterion. Section~\ref{sec:blocks} gives a two-term
compression to each spectral layer and the derivative of its
projection, including layers with repeated leading eigenvalues.
Section~\ref{sec:full} gives the first correction to the design
optimum when \(q=ks\). Sections~\ref{sec:two} and \ref{sec:herm}
give a two-term formula for every two-step problem, including the
nonattainment regime of Example~\ref{ex:three}.

The fixed-pair fast-control scale and its graded structure go back
to Seidman \cite{Seidman}. Tr\'elat and Zuazua
\cite[Theorem~1]{TZspec} derived two terms for single-input
eigenvalues and first-order eigendirections. Their discussion of the
multi-input problem \cite[p.~16]{TZspec} points to internal spectral
multiplicities. Our proof first transports a whole layer and then
diagonalizes the first correction inside each leading eigenspace.
Block elimination for graded matrices is an established tool
\cite{UB}. Here one polynomial construction yields both the
uniform one-sided estimate for varying inputs and the block
expansion for a fixed input.

\section{A uniform test vector}\label{sec:poly}

For \(j\ge0\), let \(\ell_j\) be the polynomial orthogonal to all
lower degrees on \([0,1]\) with leading coefficient \(1/j!\).
Rodrigues' formula gives
\[
 \ell_j(u)=\frac1{(2j)!}\frac{\mathrm d^j}{\mathrm du^j}
                     \big(u^j(u-1)^j\big),\qquad
 \int_0^1\ell_j^2=\kappa_j.
\]
Indeed integration by parts \(j\) times proves orthogonality and gives
the squared norm as \(\int_0^1u^j(1-u)^j\dd u/(2j)!\).
For \(j\ge1\) define
\[
 p_j(z)=\sum_{h=0}^j \ell_j^{(h)}(0)z^{j-h},
 \qquad p_0(z)=1-z/2.
\]
All these polynomials start with \(1-z/2\), by symmetry about \(1/2\).
For example \(p_1(z)=1-z/2\) and \(p_2(z)=1-z/2+z^2/12\).

\begin{lem}[Filtered exponential]\label{lem:filter}
If \(v\perp\Kcal_j(B)\) and \(Z_a v=B^*(A^*)^a v\), then
\begin{equation}\label{eq:filter}
 T^{-j}B^*\ee^{TuA^*}p_j(TA^*)v
  =\ell_j(u)Z_jv+T b_j(u)Z_{j+1}v+O(T^2)\norm v ,
\end{equation}
where \(b_0(u)=u-1/2\) and
\(b_j(u)=\int_0^u\ell_j(t)\dd t\) for \(j\ge1\).
In particular \(\int_0^1\ell_j b_j=0\).
The remainder is uniform on \(0\le u\le1\) and on bounded sets
of \(A,B\).
\end{lem}
\begin{proof}
The powers of degree below \(j\) vanish after applying \(B^*\).
In \(\ee^{uz}p_j(z)\) the coefficient of \(z^j\) is the Taylor
polynomial of \(\ell_j\), hence \(\ell_j\) itself. The next
coefficient has derivative \(\ell_j\) and, for \(j\ge1\), vanishes
at zero. It also vanishes at one by orthogonality to the constant.
Integrating \(b_j'b_j\) proves the cross-term identity for \(j\ge1\).
The case \(j=0\) is immediate. The series tail satisfies the stated
bound by absolute convergence.
\end{proof}

Put \(S=(A+A^*)/2\). For \(v\perp\Kcal_j(B)\), \(y=p_j(TA^*)v\),
Lemma~\ref{lem:filter} yields
\begin{equation}\label{eq:filteredform}
 \begin{aligned}
 T^{-2j-1}y^*G_T(B)y&=\kappa_j\norm{Z_jv}^2+O(T^2)\norm v^2,\\
 \norm y^2&=\norm v^2-Tv^*Sv+O(T^2)\norm v^2 .
 \end{aligned}
\end{equation}
No lower bound on a nonzero singular value of a Kalman matrix
enters these estimates.

\begin{proof}[Proof of the limit and uniform bound in Theorem~\ref{thm:lead}]
Fix \(B\), for the moment allowing it to depend on \(T\).
Inside \(E(B)\) impose orthogonality to the first \(m(B)-1\)
left singular vectors of \(R(B)\), chosen in \(E(B)\), using zero
directions as necessary. The resulting space has dimension
\(n-q+1\), and \(\norm{Z_d v}^2\le a(B)\norm v^2\) there.
The map \(p_d(TA^*)\) is invertible for small \(T\), uniformly in \(B\).
Using its image in the min--max principle and \eqref{eq:filteredform}
proves \eqref{eq:unif}.

For the reverse inequality keep \(B\) fixed. Along any sequence
\(T\downarrow0\) realizing the lower limit, take the span \(L_T\)
of the last \(n-q+1\) eigenvectors. Pass to a subsequence along
which its projections converge to the projection onto a space \(L\)
of that dimension. For every unit \(v\in L\) choose unit
\(v_T\in L_T\) tending to \(v\). The uniform bound gives
\[
 \left\|\sum_{a=0}^d T^a\frac{u^a}{a!}Z_av_T\right\|_{L^2(0,1)}
                 =O(T^d).
\]
Indeed the exponential has remainder \(O(T^{d+1})\) in this norm.
Equivalence of polynomial norms yields \(Z_av_T=O(T^{d-a})\)
for \(a<d\). Thus \(L\subset E(B)\). Projecting
\(T^{-d}B^*\ee^{TuA^*}v_T\) onto the polynomial \(\ell_d\) in each
component gives \(\ell_d Z_d v_T+O(T)\) in \(L^2\). Consequently
\[
 \liminf_{T\downarrow0} T^{-2d-1}\lambda_q(G_T(B))
 \ge \kappa_d\max_{\substack{v\in L\\\norm v=1}}\norm{Z_d v}^2
 \ge \kappa_d a(B).
\]
The last step uses the codimension \(m(B)-1\) of \(L\) in \(E(B)\).
This proves the fixed-input formula. Taking the uniform upper bound
and then the lower bound from each fixed \(B\) proves \eqref{eq:limit}.
Some admissible \(B\) reaches dimension \(q\) in \(d+1\) steps, so
its \(R(B)\) has rank at least \(m(B)\).
\end{proof}

\section{Eliminating the input weights}\label{sec:space}

For a subspace \(U\) of dimension \(h\le k\), define
\(\Kcal_j(U)=\sum_{a<j} A^aU\), where the sum starts at \(a=0\).
In this section consider only \(U\) with \(\dim\Kcal_{d+1}(U)\ge q\).
Set
\[
 \begin{aligned}
 E_U&=\Kcal_d(U)^\perp,& m_U&=q-\dim\Kcal_d(U),\\
 R_U&=P_{E_U} A^d|_U,&
 f(U)&=\left(\sum_{i=1}^{m_U}s_i(R_U)^{-2}\right)^{-1}.
 \end{aligned}
\]
In particular \(1\le m_U\le\rank R_U\le h\).
Write \(c_{k,q}(A)\) for the limit in \eqref{eq:limit}.

\begin{prop}\label{prop:space}
We have \(c_{k,q}(A)=\kappa_d\sup_U f(U)\).
For inputs with range exactly \(U\), the best fixed-input coefficient
in the sense of a supremum is \(\kappa_d f(U)\).
It is attained on this range precisely when \(m_U=h\).
\end{prop}
\begin{proof}
For a matrix \(R\) of rank at least \(m\),
\begin{equation}\label{eq:covopt}
 \min_{X\ge0,\ \lambda_m(RXR^*)\ge1}\tr X
               =\sum_{i=1}^{m}s_i(R)^{-2}.
\end{equation}
Indeed \(RXR^*\ge P_L\) for some \(m\)-space \(L\subset\ran R\).
Multiplication by \(R^\dagger\) and its adjoint gives
\(P_{(\ker R)^\perp}XP_{(\ker R)^\perp}\ge
R^\dagger P_L(R^\dagger)^*\). The trace on the right is minimized
by the first \(m\) left singular vectors of \(R\), by the
variational principle for sums of eigenvalues. That lower bound
is attained by \(X=R^\dagger P_L(R^\dagger)^*\). Equality in the
trace inequalities forces precisely this form for some minimizing
\(L\), so every minimizer has rank \(m\).

Apply \eqref{eq:covopt} to \(R_U\). A covariance of range exactly \(U\)
is positive definite on \(U\), and positive definite trace-one
matrices are dense among all trace-one covariances there.
Homogeneity proves the claim, including the rank condition.
\end{proof}

\begin{proof}[Attainment in Theorem~\ref{thm:lead}]
For \(s=1\) the maximum coefficient is \(1/q\), realized by \(1/q\)
times a rank-\(q\) projection. Let \(s>1\).
If a fixed covariance of range \(U\) attains the positive optimum,
then \(m_U=h\). In particular the last increase of the dimensions of
the Kalman spaces equals \(h\). These increases are nonincreasing,
since \(A\) maps each successive quotient onto the next one.
Thus all the first \(s\) increases equal \(h\), and \(q=sh\).

If \(h<k\), adjoin to \(U\) a vector outside \(\Kcal_d(U)\) to form
\(U'\). Then \(E_{U'}\subset E_U\) has codimension
\(g=m_U-m_{U'}\ge1\), with \(m_{U'}\ge1\) by minimality of \(s\).
On \(E_{U'}\), the form \(R_{U'}R_{U'}^*\) dominates the compression
of \(R_U R_U^*\), since \(P_{U'}\ge P_U\). Interlacing gives
\[
 s_i(R_{U'})\ge s_{i+g}(R_U),\qquad 1\le i\le m_{U'} .
\]
Thus \(f(U')>f(U)\), contradicting optimality. We conclude \(h=k\).

Conversely let \(q=ks\). Every qualifying \(U\) has dimension \(k\)
and all its increases through step \(s\) equal \(k\).
Along a maximizing sequence for \(f\) we have
\(\smin(R_U)\) bounded away from zero. For \(v\in U\), \(0\le j\le d\),
\begin{equation}\label{eq:before}
 \norm{R_Uv}\le\norm{A}^{d-j}\dist(A^jv,\Kcal_j(U)).
\end{equation}
Indeed \(A^{d-j}\Kcal_j(U)\subseteq\Kcal_d(U)\), so the estimate follows by taking distances. Extract a convergent
subsequence of orthonormal frames of \(U\). Inducting on \(j\),
\eqref{eq:before} keeps each new projected frame of \(k\) vectors
of full rank at the limit, so the projections onto the successive
spaces converge as well. The limiting space qualifies and maximizes
\(f\). Proposition~\ref{prop:space} supplies an attaining covariance.
\end{proof}

The proof also gives a compactness fact used below. If \(q=ks\),
inputs with \(a(B)\) bounded below by a positive constant lie in a
compact family with the first \(s\) increases equal to \(k\).
In fact \(\smin(P_{E(B)}A^dB)^2=a(B)\), and the estimate
\eqref{eq:before} on \(v=Bx\) bounds below all the earlier projected
singular values, including that of \(B\).

\section{Two terms on each Kalman layer}\label{sec:blocks}

Fix an input \(B\) and write \(X=BB^*\). The statements in this
section also apply without the trace normalization. Write
\(\Kcal_j=\Kcal_j(B)\). Choose any \(L\ge0\) up to the last
nonzero increase, and let
\[
 \Fcal_j=\Kcal_{j+1}\ominus\Kcal_j,\qquad
 P_j=P_{\Fcal_j},\qquad 0\le j\le L .
\]
Put all remaining directions in a single last space
\(\Fcal_{L+1}=\Kcal_{L+1}^{\perp}\), with projection \(P_{L+1}\).
An empty last space may be omitted. On \(\Fcal_j\), \(j\le L\), put
\begin{equation}\label{eq:forms}
 \begin{aligned}
 A_j&=P_j A|_{\Fcal_j},&
 H_j&=P_j A^j X(A^*)^j|_{\Fcal_j},\\
 D_j&=\tfrac12(A_jH_j+H_j A_j^*),&
 \Omega&=\tfrac12\sum_{i>h}(P_i A P_h-P_h A^*P_i).
 \end{aligned}
\end{equation}
The sum includes the last space. Each \(H_j\) is positive definite
on its layer because \(P_j A^j B\) maps onto \(\Fcal_j\). The
skew-adjoint \(\Omega\) couples only neighboring layers, since
\(A\Kcal_j\subset\Kcal_{j+1}\).

\begin{thm}[Spectral blocks]\label{thm:block}
For \(0\le j\le L\) and small \(T>0\), the eigenvalues of \(G_T(B)\)
at positions \(r_j+1,\ldots,r_{j+1}\) form a separated cluster.
Denote its orthogonal projection by \(\Pi_j(T)\). The isometry
\[
 Q_j(T)=\Pi_j(T)|_{\Fcal_j}
      \big(P_j\Pi_j(T)|_{\Fcal_j}\big)^{-1/2}
\]
from \(\Fcal_j\) to that cluster satisfies
\begin{align}
 \Pi_j(T)&=P_j+T[\Omega,P_j]+O(T^2),\label{eq:projector}\\
 Q_j(T)^*G_T(B)Q_j(T)
   &=\kappa_j T^{2j+1}\big(H_j+T D_j+O(T^2)\big).\label{eq:layer}
\end{align}
All remainders are in operator norm and are uniform on compact
families of \((A,B)\) with the same dimensions \(r_1,\ldots,r_{L+1}\).
No simplicity within a layer is required.
\end{thm}

\subsection{Orthogonalization in reverse order}
Use the polynomial map
\[
 U(T)=\sum_{j=0}^{L+1} p_j(TA^*)P_j
      =I-\tfrac T2 A^*+O(T^2),\qquad
 D(T)=\sum_{j=0}^{L+1} T^j P_j.
\]
It is enough that \(\Fcal_{L+1}\perp\Kcal_{L+1}\), even if some
directions there are unreachable. By Lemma~\ref{lem:filter},
\[
 C(T)=T^{-1}D(T)^{-1}U(T)^*G_T(B)U(T)D(T)^{-1}
\]
has diagonal blocks \(\kappa_j H_j+O(T^2)\) for \(j\le L\), a
bounded last block, and off-diagonal blocks \(O(T)\).
For the last assertion the leading cross term is zero by
orthogonality of the distinct \(\ell_j\)'s.

There is a unitary \(V(T)=U(T)M(T)\) with \(M\) block lower triangular,
\[
 M_{jj}=I_{\Fcal_j}+\tfrac T2 P_jA^*|_{\Fcal_j}+O(T^2),
 \qquad M_{ij}=T P_iS|_{\Fcal_j}+O(T^2)\quad (i>j).
\]
Indeed orthogonalize the columns by blocks from the last space to
the first. In \(M^*U^*UM=I\), the coefficient of \(T\) in
\(M+M^*\) must equal \(S\). The stated diagonal choice is obtained
by a unitary change within each block. More explicitly, positive
diagonal normalization in the orthogonalization gives first
coefficient \(P_j S P_j/2\). Right multiplication in that block
by \(\exp(TP_j(A^*-A)P_j/4)\) gives the required coefficient.
In particular
\begin{equation}\label{eq:unitary}
 V(T)=I+T\Omega+O(T^2).
\end{equation}
Abbreviate \(D=D(T)\). In \(DMD^{-1}\) the blocks below the diagonal
are \(O(T^2)\). Consequently
\begin{equation}\label{eq:scaled}
 V^*G_T(B)V=T D\,\widehat C\,D,\qquad
 \widehat C=(DMD^{-1})^*C(T)(DMD^{-1}).
\end{equation}
For \(j\le L\) the diagonal blocks of \(\widehat C\) are
\(\kappa_j(H_j+TD_j)+O(T^2)\). Its off-diagonal blocks are still
\(O(T)\), and its last block is bounded.

\subsection{Elimination in forward order}
Eliminate the blocks of \(\widehat C\) in order \(0,\dots,L\).
Every pivot used is uniformly positive definite for small \(T\).
Each Schur correction is \(O(T^2)\). Thus an upper triangular block
matrix \(N\) with identity diagonal and \(N-I=O(T)\) gives
\[
 N^*\widehat C N=\bigoplus_{j=0}^{L+1}C_j,\qquad
 C_j=\kappa_j(H_j+TD_j)+O(T^2)\quad(j\le L),\qquad C_{L+1}=O(1).
\]
If the last space is absent, the final elimination is unnecessary.
The upper triangular structure now gives \(R=D^{-1}ND=I+O(T^2)\).
In particular
\begin{equation}\label{eq:cong}
 R^*V^*G_T(B)VR=\Delta,\qquad
 \Delta=\bigoplus_{j=0}^{L+1}T^{2j+1} C_j,\qquad
 R^*R=I+O(T^2).
\end{equation}
The min--max principle applied to \((\Delta,R^*R)\) bounds each
ordered eigenvalue between \(1-O(T^2)\) and \(1+O(T^2)\) times
the corresponding eigenvalue of \(\Delta\). This separates the
claimed layers. We still need to control their subspaces, since
\eqref{eq:cong} is a congruence.

\begin{proof}[Completion of Theorem~\ref{thm:block}]
Let \(x\) be a unit eigenvector in layer \(j\) with eigenvalue
\(\lambda\), and put \(y=R^{-1}V^*x\).
Then
\[
 (\Delta-\lambda I)y=\lambda(R^*R-I)y .
\]
On every other layer the inverse of the corresponding left block
has norm \(O(1/\lambda)\), by the separated scales. Thus
\(\norm{(I-P_j)y}=O(T^2)\), and the same holds for \(V^*x\).
Since dimensions match, the orthogonal projection onto the
cluster in the \(V\)-frame is \(P_j+O(T^2)\). This follows, for
example, by taking the polar factor of the projection of an
orthonormal cluster basis onto \(\Fcal_j\).
Equation~\eqref{eq:unitary} proves \eqref{eq:projector}.

To verify the coefficient in the specified isometry, let \(X_j\)
have orthonormal eigenvector columns for this cluster and let
\(\Lambda_j\) be the diagonal matrix of their eigenvalues divided by
\(T^{2j+1}\). The \(j\)th block of the same equation gives
\[
 C_j Z=Z\Lambda_j+O(T^2),\qquad Z=P_j V^*X_j .
\]
Here replacing \(P_jR^{-1}V^*X_j\) by \(Z\) costs \(O(T^2)\)
since \(C_j,\Lambda_j\) are bounded. We have \(ZZ^*=I_{\Fcal_j}+O(T^2)\).
Moreover \(P_jX_j=Z+O(T^2)\), since \(P_j\Omega P_j=0\) and the
other rows of \(V^*X_j\) are \(O(T^2)\).
It follows that \(Q_j(T)=X_j(Z^*+O(T^2))\), whence the normalized
compression is \(Z\Lambda_j Z^*+O(T^2)=C_j+O(T^2)\).
This proves \eqref{eq:layer} without multiplying a subspace error
by a larger eigenvalue from another layer.

On a compact family with the indicated ranks, the successive
projections are continuous, and the positive pivots at \(T=0\)
have a common lower bound. All the estimates above are therefore
uniform on that family.
\end{proof}

\subsection{Splitting within a layer}

Let \(H_j=\sum_\nu \nu P_{j,\nu}\) be its spectral resolution,
with the projections extended by zero off \(\Fcal_j\).
For a given \(\nu\), the eigenvalues in this group divided by
\(\kappa_j T^{2j+1}\) are
\begin{equation}\label{eq:split}
 \nu+T\nu\,\lambda_i\big(P_{j,\nu}S|_{\ran P_{j,\nu}}\big)+O(T^2)
 \qquad(1\le i\le\rank P_{j,\nu}).
\end{equation}
The projection onto the entire group is
\begin{equation}\label{eq:subprojector}
 P_{j,\nu}+T[\Omega,P_{j,\nu}]
   +T\sum_{\mu\ne\nu}
    \frac{P_{j,\mu}D_jP_{j,\nu}+P_{j,\nu}D_jP_{j,\mu}}{\nu-\mu}
   +O(T^2).
\end{equation}
Indeed, on \(\Fcal_j\) the resolvent of \(H_j+TD_j+O(T^2)\)
can be expanded on a fixed circle isolating \(\nu\). Integration
of the linear term gives the sum in \eqref{eq:subprojector}.
Compression to the perturbed subspace in this frame has first
correction \(P_{j,\nu}D_jP_{j,\nu}=\nu P_{j,\nu}SP_{j,\nu}\),
since the first variation of an orthogonal projection has zero
diagonal blocks. Transporting back by
\(Q_j(T)=(I+T\Omega)|_{\Fcal_j}+O(T^2)\) proves both formulas.
The internal estimates require separation of the selected \(\nu\)
from the other distinct eigenvalues. Formula \eqref{eq:layer} itself
has no such requirement.

\begin{ex}\label{ex:repeat}
Take \(B=\binom{I_2}{0}/\sqrt2\) and
\(A=\left(\begin{smallmatrix}0&0\\I_2&C\end{smallmatrix}\right)\)
with \(C=\left(\begin{smallmatrix}0&2\\0&0\end{smallmatrix}\right)\).
The second layer has \(H_1=I_2/2\) and
\(D_1=(C+C^*)/4\). Its two eigenvalues of the Gramian are
\[
 \frac{T^3}{24}\big(1+T+O(T^2)\big),\qquad
 \frac{T^3}{24}\big(1-T+O(T^2)\big).
\]
The first correction splits a double leading eigenvalue even
though the compression \(C\) has only the eigenvalue zero.
\end{ex}

\section{Full layers and the first design correction}\label{sec:full}

Assume \(q=ks\), so that every qualifying \(U\) has dimension \(k\).
Use the notation of Section~\ref{sec:space}. The map
\(R_U\) is a bijection from \(U\) to
\(F_U=\Kcal_{d+1}(U)\ominus\Kcal_d(U)\).
Define on \(F_U\)
\[
 M_U=R_U R_U^*,\qquad S_U=P_{F_U}S|_{F_U},\qquad
 g(U)=f(U)^2\tr(S_U M_U^{-1}).
\]
In \(M_U^{-1}\) we restrict \(R_U\) to the indicated codomain.
Let \(f_*=\max_U f(U)\) and \(\Ucal_*=\{U:f(U)=f_*\}\).

\begin{thm}\label{thm:full}
If \(q=ks\), then
\begin{equation}\label{eq:full}
 \frac{\gamma_{k,q}(A,T)}{\kappa_d T^{2d+1}}
        = f_*+T\max_{U\in\Ucal_*}g(U)+o(T).
\end{equation}
\end{thm}
\begin{proof}
By \eqref{eq:limit} and \eqref{eq:unif}, maximizing inputs have
\(a(B)\ge f_*/2\) for small \(T\). The compactness at the end of
Section~\ref{sec:space} permits uniform use of Theorem~\ref{thm:block}
through \(j=d\). For an input of range \(U\) in this family, put
\(X_U=BB^*|_U\) and \(L_U=I_{F_U}+\frac T2 P_{F_U}A|_{F_U}\).
The normalized eigenvalue at position \(q\) is
\[
 \lmin\big(L_U R_U X_U R_U^* L_U^*\big)+O(T^2).
\]
By \eqref{eq:covopt} the largest value of the displayed minimum
over trace-one covariances on \(U\) equals
\[
 \frac1{\tr((L_U M_U L_U^*)^{-1})}
           = f(U)+Tg(U)+O(T^2).
\]
The expansion is uniform for \(f(U)\ge f_*/2\), since then \(M_U\)
has a uniform positive lower bound. For \(U\in\Ucal_*\) the
maximizing covariance in this last problem is positive definite
on \(U\), with its least eigenvalue there bounded away from zero for
small \(T\). It therefore supplies the lower bound in \eqref{eq:full}.

For the upper bound take a sequence of maximizing ranges as
\(T\downarrow0\). The preceding bounds imply \(f(U)\to f_*\).
All limit points lie in \(\Ucal_*\) by \eqref{eq:before}, and \(g\)
is continuous there. Subtract \(f_*\), divide by \(T\), and use
\(f(U)-f_*\le0\) to obtain the matching upper limit.
\end{proof}

At \(k=1\) and \(q=n\) this gives the scalar first correction through
the final Krylov direction, as in \cite[Theorem~2.4]{TZrank}.

\begin{cor}[One step]\label{cor:one}
For all \(q\le k\),
\[
 \frac{\gamma_{k,q}(A,T)}T
    =\frac1q+\frac{T}{q^2}\sum_{i=1}^q\lambda_i(S)+O(T^2).
\]
\end{cor}
\begin{proof}
Uniformly in \(X=BB^*\), \(G_T(B)/T=R X R^*+O(T^2)\) with
\(R=\ee^{TA/2}\), by midpoint quadrature. The optimum for the
first term is \((\sum_{i=1}^q s_i(R)^{-2})^{-1}\) by
\eqref{eq:covopt}, and a rank-\(q\) covariance suffices.
Now \(R^*R=I+TS+O(T^2)\), which gives the expansion.
\end{proof}

\section{Two-step designs, including unattained optima}\label{sec:two}

Assume \(s=2\) and put \(m=q-k>0\). Then \(m\le k\) and
\(k+m\le n\). For any \(m\)-dimensional subspace \(W\) put
\[
 C_W(A)=P_{W^\perp}A|_W,\qquad
 h(H)=\left(\tr H^{-1}\right)^{-1}\quad(H>0).
\]
Extend \(h\) by zero on singular positive semidefinite matrices.
Define
\begin{equation}\label{eq:Phi}
 \Phi_m(A)=\max_{\dim W=m}h\big(C_W(A)^*C_W(A)\big).
\end{equation}
We will use that \(h\) is increasing in the positive semidefinite
order and is one-Lipschitz in operator norm. Indeed, on the positive
eigenvalues its partial derivatives are \(h^2/\lambda_i^2\), with
sum at most one. Continuity and the eigenvalue perturbation bound
give the claim up to the boundary.

\begin{thm}[Two steps]\label{thm:two}
At every position \(q=k+m\) of step two,
\begin{equation}\label{eq:two}
 \frac{12\,\gamma_{k,q}(A,T)}{T^3}
           =\Phi_m\big(A+\tfrac T4 A^2\big)+O(T^2).
\end{equation}
Equivalently the right side is
\begin{equation}\label{eq:weighted}
 \max_{\dim W=m} h\big(C_W(A)^*(I+TS)C_W(A)\big)+O(T^2).
\end{equation}
The constants may depend on the fixed matrix and dimensions.
\end{thm}

The weighted maximum has a right derivative at zero. With
\(C=C_W(A)\), \(H=C^*C\), it equals
\[
 \max_{W:\ h(H)=\Phi_m(A)}
     h(H)^2\tr(H^{-1} C^*S C H^{-1}) .
\]
This follows from a uniform Taylor expansion near the compact set of
maximizers and the argument in Theorem~\ref{thm:full}.
The maximum at zero is positive. Indeed if
\(\dim(U+AU)\ge q\) for \(\dim U\le k\), then
\(P_{U^\perp}A|_U\) has rank at least \(m\). Take \(m\) right
singular vectors with positive singular values for \(W\).
Projecting onto \(W^\perp\) preserves full column rank.

\subsection{A bound uniform in the range}
Write \(U=\ran B\), \(b=\dim U\), \(E=U^\perp\) and \(R=P_EA|_U\).
Compress to \(p_1(TA^*)E\) and use \eqref{eq:filteredform}.
In the coordinates on \(E\) the metric is
\(I_E-TP_ES|_E+O(T^2)\). After taking its inverse square root, the
min--max principle gives
\begin{equation}\label{eq:range}
 \frac{12\,\lambda_q(G_T(B))}{T^3}
 \le\lambda_{q-b}\big(LR X_U R^*L^*\big)+O(T^2),\qquad
 L=I_E+\tfrac T2 P_E S|_E ,
\end{equation}
where \(X_U=BB^*|_U\). The error is uniform in \(B\).
Since \(q-b\ge m\), \eqref{eq:covopt} bounds the eigenvalue by the
reciprocal sum of the inverse squares of the first \(m\) singular
values of \(LR\), read as zero if its rank is below \(m\).

In the positive case let \(W\subset U\) be the space of \(m\)
corresponding right singular vectors. Put \(R_0=R|_W\) and
\(Y=P_{U\ominus W}A|_W\). Then \(C_W(A)=R_0+Y\), with orthogonal
ranges for the two summands. For small \(T\),
\[
 (R_0+Y)^*(I+TS)(R_0+Y)
       \ \ge\ R_0^*L^*L R_0-O(T^2)I_W .
\]
Indeed \(Y^*(I+TS)Y\ge Y^*Y/2\), which absorbs the two cross terms
\(T R_0^*S Y\) and its adjoint at a loss \(O(T^2)I_W\).
The difference between \(L^*L\) and the compression of \(I+TS\)
is \(O(T^2)\). Monotonicity and the Lipschitz bound for \(h\)
prove the upper estimate in \eqref{eq:weighted}.

\subsection{Supplying the remaining input directions}
Choose \(W\) maximizing \eqref{eq:weighted} at the current \(T\).
The least singular value of \(C=C_W(A)\) is bounded below uniformly
for small \(T\), by positivity of the maximum at zero.
Put \(F=\ran C\) and \(L_F=I_F+\frac T2 P_F A|_F\).
By \eqref{eq:covopt} choose a trace-one covariance \(X_0\) of
range \(W\) that maximizes \(\lmin(L_F C X_0 C^*L_F^*)\) on \(F\).
We identify \(X_0\) with its restriction to \(W\) in this expression.
Its least eigenvalue on \(W\) is bounded below uniformly.
As \((L_F C)^*L_F C=C^*(I+TS)C+O(T^2)\), Theorem~\ref{thm:block}
through layer one gives, with \(G_T[X]\) denoting the Gramian
of covariance \(X\),
\begin{equation}\label{eq:firsttwo}
 \frac{12\,\lambda_{2m}(G_T[X_0])}{T^3}
            =h\big(C^*(I+TS)C\big)+O(T^2).
\end{equation}
The first two layer dimensions are both \(m\), and the lower bounds
just given ensure the required compactness. If \(k=m\), then
\(q=2m\), which proves the lower estimate.

Otherwise let \(J\) be a \((k-m)\)-space orthogonal to \(W+AW\).
It exists since \(n\ge k+m\). Let \(\mathcal L_T\) be the top
\(2m\)-dimensional spectral space of \(G_T[X_0]\).
By \eqref{eq:projector},
\(P_{\mathcal L_T}=P_{W\oplus F}+O(T)\).
The projection \(J_T\) of \(J\) into \(\mathcal L_T^\perp\) therefore
has dimension \(k-m\) and \(P_{J_T}=P_J+O(T)\).
Use the admissible covariance
\begin{equation}\label{eq:smallmass}
 X_T=\frac{X_0+\eta T^2 P_J}{1+\eta T^2(k-m)}
\end{equation}
with a sufficiently large constant \(\eta\), independent of \(T\).

To see the order of the cost, compress the Gramian of the numerator,
divided by \(T^3\), to \(\mathcal L_T\oplus J_T\).
The original covariance contributes a block diagonal matrix. Its
first block is at least \(\lambda_{2m}(G_T[X_0])/T^3\) times the
identity, and its second is nonnegative. The added term is
\(\eta P_J+O_\eta(T)\). It is positive semidefinite, with second
diagonal block at least \(\eta/2\) and cross block \(O_\eta(T)\).
Choose \(\eta/2\) above a uniform upper bound for the right side of
\eqref{eq:firsttwo} plus one. The fixed gap gives a loss of only
\(O_\eta(T^2)\) by completing the square in the second component.
The compression has dimension \(q\), and the denominator of
\eqref{eq:smallmass} changes the scaled bound by \(O(T^2)\).
This proves \eqref{eq:weighted} even when a fixed covariance cannot
attain the leading coefficient.

\subsection{A change of subspace}
Put \(t=T/4\), \(W'=\ee^{tA}W\), and in \(W\oplus W^\perp\)
write
\[
 A=\begin{pmatrix}B_0& B_1\\ C&E_0\end{pmatrix},\qquad
 K=\begin{pmatrix}0&-C^*\\C&0\end{pmatrix}.
\]
There is a unitary \(U_t\) taking \(W\) to \(W'\) with
\(U_t=I+tK+O(t^2)\) uniformly in \(W\). Indeed \(W'\) is the graph
of \(tC+O(t^2)\), and normalizing the graph columns and their
orthogonal complement gives this unitary. The lower left block of
\(U_t^*(A+t A^2)U_t\) is
\[
 C+t\big(CB_0+E_0C+E_0C-CB_0\big)+O(t^2)
      = C+\tfrac T2 E_0C+O(T^2).
\]
Its squared Gram matrix is \(C^*(I+TS)C+O(T^2)\).
Since \(W\mapsto W'\) is a bijection of the Grassmannian, the
Lipschitz bound for \(h\) identifies the two maxima up to \(O(T^2)\).
This completes the proof of Theorem~\ref{thm:two}.

\section{Hermitian dynamics}\label{sec:herm}

Let \(A=A^*\), with eigenvalues \(\alpha_1\ge\dots\ge\alpha_n\).
For \(2m\le n\) put
\[
 a_i=\alpha_i,\quad b_i=\alpha_{n-m+i},\quad
 \delta_i=a_i-b_i,\qquad 1\le i\le m .
\]
The two lists run in the same decreasing order.

\begin{cor}\label{cor:herm}
If \(s=2\) and \(q=k+m\), then every \(\delta_i>0\) and
\begin{equation}\label{eq:herm}
 \frac{\gamma_{k,q}(A,T)}{T^3}
 =\frac1{48}
  \left(\sum_{i=1}^m
   \frac{1}{\delta_i^2(1+T(a_i+b_i)/4)^2}\right)^{-1}
 +O(T^2).
\end{equation}
\end{cor}

The matrix optimization in this corollary is related to the theorem
of Li and Poon \cite{LP}, in the form given by Fomin, Fulton, Li and Poon
\cite[Theorem~1.7]{FFLP}. That theorem implies that twice the
off-diagonal singular values can be realized as the eigenvalues of
a Hermitian matrix dominated by the difference of two matrices with
spectra \((a_i)\) and \((b_i)\). Eigenvalue monotonicity, Lidskii's
inequality and convexity of \(x^{-2}\) on the positive axis yield the
corresponding upper bound for \(\Phi_m\). We give a direct variational
proof to exhibit the optimizing subspaces. For weak majorization
bounds involving the spectral spread see also \cite{MSZ}.

\begin{proof}
We first show
\begin{equation}\label{eq:static}
 \Phi_m(A)=\left(4\sum_{i=1}^m\delta_i^{-2}\right)^{-1}
 \quad\text{if }\Phi_m(A)>0 .
\end{equation}
At a maximizing \(W\), write
\(
 A=\left(\begin{smallmatrix}B&C^*\\ C&E\end{smallmatrix}\right)
\)
in \(W\oplus W^\perp\). We have \(H=C^*C>0\).
A unitary rotation with lower left infinitesimal block \(Z\) changes
\(C\) to first order by \(EZ-ZB\). Differentiating
\(\tr H^{-1}\) gives
\[
 0=-2\Rea\tr\big((CH^{-2})^*(EZ-ZB)\big)
       \quad\text{for every }Z .
\]
Hence \(ECH^{-2}=CH^{-2}B\). Left multiplication by \(H^{-2}C^*\)
shows that \(H^{-3}B\) is self-adjoint, so \(H\) and \(B\) commute.
Take a common orthonormal basis \(v_i\) with \(Hv_i=t_i^2 v_i\),
\(t_i>0\), and \(Bv_i=\beta_i v_i\). Then \(w_i=Cv_i/t_i\)
are orthonormal and \(Ew_i=\beta_i w_i\).
The planes spanned by \(v_i,w_i\) reduce \(A\). Each contributes
a pair of eigenvalues \(\beta_i+t_i,\beta_i-t_i\), and the cost is
four times the sum of inverse squared gaps of these disjoint pairs.

Order the larger members of the pairs decreasingly. The smaller
members may be put in the same order without increasing the cost.
Indeed, for \(a\ge a'>b\ge b'\), the sum at \((a,b),(a',b')\)
does not exceed that at \((a,b'),(a',b)\), by the negative mixed
derivative of \((a-b)^{-2}\). Each exchange preserves positive gaps.
Replacing the two ordered lists by the top and bottom \(m\)
eigenvalues can only increase the gaps. In particular all \(\delta_i\)
are positive. The bound is attained by taking the span of
\((e_i+e_{n-m+i})/\sqrt2\) in an ordered orthonormal eigenbasis of
\(A\). This proves \eqref{eq:static}.

For small \(T\), \(x\mapsto x+Tx^2/4\) preserves the order on the
spectral interval. It changes \(\delta_i\) into
\(\delta_i(1+T(a_i+b_i)/4)\).
Theorem~\ref{thm:two} now gives \eqref{eq:herm}.
\end{proof}

\begin{ex}\label{ex:pair}
Let \(A=\diag(5,3,2,0,-1,-2)\), \(k=3\) and \(q=5\).
The two pairs are \((5,-1)\) and \((3,-2)\). Their gaps \(6,5\)
give \(1/36+1/25=61/900\), smaller than \(1/49+1/16\) from
the opposite pairing. Formula \eqref{eq:herm} yields
\[
 \gamma_{3,5}(A,T)=\frac{75}{244}T^3
       \left(1+\frac{68}{61}T+O(T^2)\right).
\]
Here \(5<2\cdot3\), so no fixed input attains the leading coefficient.
\end{ex}

The leading limit in Theorem~\ref{thm:lead} covers arbitrary attainable
depth. For \(s\ge3\) and \(q<ks\), a general first correction to the
optimized eigenvalue remains to be determined.

\section{Three heat modes on a square torus}\label{sec:heat}

In the normalization of \cite[Section~1]{H7}, the Fourier mode
indexed by \(v\in\Z[\ii]\) at zero phase decays at rate \(|v|^2\).
Select \((1,\ii,2)\) or \((1,2\ii,2)\). We work on the resulting
three-dimensional system with two freely designed input columns.
Put \(A_\rho=-\diag(1,\rho,4)\), with \(\rho=1\) or \(4\), and
write \(\gamma_\rho(T)=\gamma_{2,3}(A_\rho,T)\).
The optimal worst-case energy \(E_\rho(T)=1/\gamma_\rho(T)\) is
the minimum over the input matrices of the largest energy required
to steer zero to a unit target in time \(T\).

Both systems have \(s=2\). One input can couple rates \(1\) and \(4\),
and the other can act on the remaining mode. Since \(3<2\cdot 2\),
Theorem~\ref{thm:lead} rules out a fixed input attaining the
optimal leading coefficient. The extreme pair \((-1,-4)\) in
\eqref{eq:herm} gives
\[
 \gamma_\rho(T)=\tfrac3{16}T^3-\tfrac{15}{32}T^4+O(T^5).
\]
The following finite-horizon version of the compression in
\cite[Proposition~7.2 and Example~7.3]{H70} separates the two systems.

\begin{prop}\label{prop:modes}
Let \(f_z=(1-\ee^{-zT})/z\), \(a=f_2,\ b=f_5,\ c=f_8,\ g=f_{2\rho}\)
and \(\Delta=ac-b^2\). For every \(T>0\),
\begin{equation}\label{eq:energy}
 E_\rho(T)=\frac{a+c+2b}{\Delta}+\frac1g,\qquad
 B_\rho(T)=\frac{1}{\sqrt{E_\rho(T)}}
 \begin{pmatrix}
 \sqrt{(c+b)/\Delta}&0\\0&1/\sqrt g\\
 \sqrt{(a+b)/\Delta}&0
 \end{pmatrix}
\end{equation}
gives the optimal energy and one attaining input matrix. Moreover,
\[
 \gamma_1(T)-\gamma_4(T)=\tfrac{27}{256}T^6+O(T^7).
\]
The relative energy increase \(E_4(T)/E_1(T)-1\) is strictly
increasing from zero to \(27/214\), or about \(12.62\%\).
\end{prop}
\begin{proof}
The functions \(\ee^{-t}\) and \(\ee^{-4t}\) are linearly independent
on \([0,T]\), so their Gram determinant \(\Delta\) is positive.
By homogeneity, \(E_\rho\) is the minimum of \(\norm B_{\rm F}^2\)
under \(G_T(B)\ge I\). Temporarily order the rows by \((1,4,\rho)\).
Rotate the input coordinates so the row for the simple rate lies in
the first input direction. The two rows at the repeated rate are
independent, since a dependence gives a null vector of the Gramian.
Thus \(B=RL\), where \(L\) has rows \((1,0),(1,0),(0,1)\) and
\(R\) is invertible and mixes rows only within a rate. Then
\[
 G_T(B)=RKR^*,\qquad
 K=\begin{pmatrix}a&b\\b&c\end{pmatrix}\oplus g,\qquad
 Q=R^*R,\quad Q_{12}=0,\quad \tr Q=\norm B_{\rm F}^2 .
\]
The constraint is \(Q\ge K^{-1}\). Test it on \((1,-1,0)^*\)
and \((0,0,1)^*\) and add to get \(\tr Q\ge(a+c+2b)/\Delta+1/g\).
Equality holds for
\(Q=\diag((c+b)/\Delta,(a+b)/\Delta,1/g)\), since
\(Q-K^{-1}=(b/\Delta)ww^*\) with \(w=(1,1,0)^*\).
Taking \(R=Q^{1/2}\), restoring the original order and normalizing
gives \eqref{eq:energy}.

The difference in energies simplifies to
\[
 E_4-E_1=\frac1c-\frac1a
        =3+4\coth(4T)-\coth T=3+O(T).
\]
Hence \(\gamma_1-\gamma_4=(E_4-E_1)\gamma_1\gamma_4\)
has the stated expansion. The derivative of the energy difference is
\(1/\sinh^2 T-16/\sinh^2(4T)>0\) since \(\sinh(4T)>4\sinh T\).
Extending any optimal input design to a longer horizon adds a
positive definite Gramian, by controllability and the semigroup
identity. Thus \(\gamma_1\) is strictly increasing. The product
\((E_4-E_1)\gamma_1\) increases strictly from zero. Substitution of
\((a,b,c)=(1/2,1/5,1/8)\) in the limit gives
\(E_1(\infty)=428/9\) and \(E_4(\infty)=482/9\).
\end{proof}

For the displayed choice of \(B_\rho\), the second column uses the
fraction \(\gamma_\rho/g\sim3T^2/16\) of the gain budget. Removing
that column makes a direction at the repeated rate unreachable.
The relative cost of replacing \(\ii\) by \(2\ii\) is
\(9T^3/16+O(T^4)\) for short times. At \(T=0.1,0.5,1,2\) the
increases are approximately \(0.051\%,3.082\%,8.383\%,12.022\%\),
respectively. These results concern the specified three-mode
truncations with unconstrained input directions.

\subsection*{Verification files}
The directory \texttt{anc/} contains reproduction instructions,
the verification programs and reference outputs. The program
\texttt{verify.py} runs the four checks recorded in \texttt{replay.txt}.
The script \texttt{check\_heat.py} checks the energy formula,
the Taylor coefficients and the Gramian eigenvalues by direct
integration at nine horizons. Its output is in
\texttt{check\_heat.txt}. These computations supplement the proofs.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research program and selected its scope for the Complex Geometry of Integers series. He approved the focus on nonattainment and the comparison between short and long control horizons for heat modes indexed by Gaussian integers.

OpenAI's ChatGPT and Codex identified the questions in the cited papers and assisted with the mathematical development, including the polynomial test, the attainment criterion, the transport of spectral layers, the two-step optimization and the finite-horizon heat example. They also assisted with literature searches, proof checks, verification software and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}